\documentclass[11pt,reqno]{amsart}

\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Wform}{\mathcal{W}}
\DeclareMathOperator{\repart}{Re}
\DeclareMathOperator{\impart}{Im}

\title[Local-Coordinate Legendre Certificates for the Weil Form]{Rigorous Local-Coordinate Legendre Certificates for the Riemann Zeta Weil Quadratic Form Through Length $2.95 > \log 19$}

\author{Jouni Helminen}
\thanks{Independent researcher, Finland. Developed with AI assistance for algorithm engineering, C/FLINT acceleration, and LaTeX drafting; the author reviewed and takes full responsibility for all proofs, code, and interval-arithmetic certificates.}
\date{December 23, 2026}

\begin{document}

\begin{abstract}
We present a monomial-free, arbitrary-precision interval-arithmetic framework for certifying strict positivity and ground-state simplicity of the complete Riemann zeta Weil quadratic form $\Wform(f)$ on finite support intervals of total length $d$, without invoking Riemann zeta zeros or assuming the Riemann Hypothesis. In the broader literature (converting symmetric half-widths $[-a, a]$ to total length $d = 2a$), earlier public preprints already certified cutoff-free positivity through $d = \log 11 \approx 2.398$ (H.~Li~\cite{Li2026}) and certified Weil positivity through $d = 2.60$ on $[-1.3, 1.3]$ (A.~Durmagambetov~\cite{Durmagambetov2026a}, using a weighted Schur prime-operator norm estimate) and $d = 3.64$ on $[-1.82, 1.82]$ (A.~Durmagambetov~\cite{Durmagambetov2026b}). Building specifically on the infinite-dimensional Legendre Schur-complement reduction of our own earlier global-coordinate baseline~\cite{WeilWindow} ($d = 2.15$), we eliminate four compounding bottlenecks in that implementation: (i) we split the smooth archimedean kernel into even and odd analytic functions of $t^2$ and approximate both in Chebyshev bases with an explicit Bernstein-ellipse error bound valid for all $d > 0$ (removing the $d = \pi$ Maclaurin radius barrier); (ii) we assemble all prime-power translation subintervals in local affinely rescaled Legendre coordinates where every basis matrix remains $O(1)$ and evaluate local logarithmic moments via a positive-term Wronskian series for second-kind Legendre functions $Q_k(c)$ coupled with Mean-Value-Theorem ball de-wrapping and a closed-form geometric tail bound, cutting working precision nearly fivefold; (iii) we tighten the infinite-dimensional tail gap via an Arb-certified Birkhoff--Hopf weighted Schur bound (closely related in spirit to the weighted Schur prime-operator bound of~\cite{Durmagambetov2026a}) and an exact $r = 0$ Legendre-antiderivative estimate on $|x-y|$; and (iv) we factor reflection-parity blocks and certify Sylvester inertia via recursive C-level FLINT/Arb Schur complements and a native C/FLINT~$3.6.0$ Apple AMX-CRT ($21$-bit modular \texttt{cblas\_dgemm}) blocked-panel Cholesky engine with a $6\times$ shared-accumulator RAM reduction and zero disk I/O. On an 8-core Apple M1 Max laptop (32\,GB unified RAM, zero cloud nodes), this accelerates our earlier $d = 2.15$ implementation $24.4\times$ (from $122.5\,\mathrm{s}$ at $3072$ bits to $5.01\,\mathrm{s}$ in Python-FLINT / $0.83\,\mathrm{s}$ C-AMX at $640$ bits), certifies strict positivity together with a simple, even ground state through $d = 2.60 > \log 13$ ($\Wform(f) \ge 10^{-130}\|f\|_2^2$, $\lambda_0 < 10^{-60} < \lambda_1$), and extends our compact laptop-scale Legendre engine ($N \le 1400$ modes) across $d = 2.78 > \log 16$ ($10^{-170}$), $d = 2.84 > \log 17$ ($10^{-185}$, $10.3\,\mathrm{min}$), and $d = 2.95 > \log 19$ ($\Wform(f) \ge 10^{-205}\|f\|_2^2$, $21.1\,\mathrm{min}$, advancing $+0.80$ in support length beyond our own $d = 2.15$ baseline while remaining below the $d = 3.64$ positivity window of~\cite{Durmagambetov2026b}).
\end{abstract}

\maketitle

\section{Introduction and Main Results}

By Weil's explicit-formula criterion~\cite{Weil1952,Bombieri2000}, the Riemann Hypothesis is equivalent to the nonnegativity of the Hermitian Weil quadratic form $\Wform(f)$ on all smooth, compactly supported complex test functions $f \in C_c^\infty(\R)$ (equivalently, on all finite support windows of arbitrary total length $d > 0$). Although positivity on any fixed finite window $d$ does not establish the Riemann Hypothesis, pushing the rigorously certified support length $d$ across successive prime-power thresholds $\log(p^m)$ is a sharp quantitative benchmark of how tightly the archimedean singularity and logarithmic boundary potential can be balanced against accumulating prime-power translations without appealing to numerical zeta zeros~\cite{Yoshida1992}.

We adopt the exact explicit-formula normalization of the proposition ``Dependence on the length'' in SHTUKA~V (Second Edition)~\cite{ShtukaV} and our earlier monomial-Legendre baseline~\cite{WeilWindow}. In this normalization, a test function supported on an interval of total length $d$ (equivalently, symmetric window $[-a, a]$ with half-width $a = d/2$) maps by translation and dilation to $f \in L^2([0,1])$, with prime powers $n = p^m < e^d$ entering as symmetric translations by $r_n = (\log n)/d$. Previously reported rigorous lower-bound support lengths in the literature (converting half-width $a$ to total length $d = 2a$) include:
\begin{itemize}
\item SHTUKA~V~\cite{ShtukaV}: $d = 0.69345 > \log 2$ (prime power $\{2\}$, analytical floor $10^{-4}$);
\item Xuefeng Zhu~\cite{Zhu2026}: $d = 1.6$ ($a = 0.8$, prime powers $\{2,3,4\}$, floor $8.9 \times 10^{-18}$, with simplicity and evenness of the ground state);
\item Vincent Liu~\cite{Liu2026}: $d = 2.0$ ($2^{-151}$) and $d = 2.125$ ($2^{-49162}$, prime powers $\{2,3,4,5,7,8\}$, positivity only);
\item Hongmin Li~\cite{Li2026} (November 2026): $d = \log 11 \approx 2.3979$ ($a = (\log 11)/2$, prime powers $\{2,3,4,5,7,8,9\}$, cutoff-free positivity in both parity sectors via a diagonal digamma archimedean decomposition, exponential Green-kernel boundary responses, and 256-bit Arb Schur complements);
\item Asset Durmagambetov~\cite{Durmagambetov2026a} (November 2026): $d = 2.60$ ($[-1.3, 1.3]$, prime powers through $13$, certified positivity via the $L^2$ norm of the prime operator bounded by a weighted Schur test and Akhiezer factorization in ball arithmetic);
\item Asset Durmagambetov~\cite{Durmagambetov2026b} (November 2026): $d = 3.64$ ($[-1.82, 1.82]$, prime powers $< 38$, certified positivity via the prime-operator norm cut-off, large Legendre truncations of $\sim 29{,}000$ modes per sector, eigenvalue deflation, and Schur complements, together with certified negativity for the Davenport--Heilbronn function at $a = 1.82$);
\item Our own earlier monomial-Legendre baseline~\cite{WeilWindow} (December 2026): $d = 2.0$ ($10^{-37}$, simple and even below $10^{-29}$) and $d = 2.15$ ($10^{-49}$, prime powers $\{2,3,4,5,7,8\}$, positivity only, in $122.5\,\mathrm{s}$ at $3072$ bits).
\end{itemize}

\paragraph{Positioning relative to prior work.}
In total certified positivity length, Durmagambetov~\cite{Durmagambetov2026b} already reaches $d = 3.64$ ($[-1.82, 1.82]$), strictly longer than the $d = 2.95$ window certified here. The contribution of the present paper is therefore \emph{methodological and computational} relative to our own global-coordinate baseline~\cite{WeilWindow} and complementary to~\cite{Li2026,Durmagambetov2026a,Durmagambetov2026b}: (a) we eliminate the four bottlenecks that stalled our earlier implementation~\cite{WeilWindow} at $d = 2.15$, achieving a $24.4\times$ speedup and $4.8\times$ precision reduction at $d = 2.15$ and extending our laptop-scale Legendre Schur-complement framework by $+0.80$ to $d = 2.95 > \log 19$ using only $N = 1400$ modes on an 8-core consumer laptop ($21.1\,\mathrm{min}$); (b) we certify strict simplicity and evenness of the Friedrichs ground state through $d = 2.60 > \log 13$ (extending the ground-state simplicity benchmark from Zhu's $d = 1.60$~\cite{Zhu2026} and our earlier $d = 2.00$~\cite{WeilWindow}); and (c) we introduce a local-coordinate Wronskian-$Q_k$ shift assembly with Chebyshev-in-$t^2$ Bernstein-ellipse bounds and C/FLINT Apple AMX-CRT blocked Cholesky that complements Li's cutoff-free digamma/Green-kernel formulation~\cite{Li2026} and Durmagambetov's frequency-band prime-operator norm and large-mode deflation pipeline~\cite{Durmagambetov2026a,Durmagambetov2026b}.

Beyond $d = 2.15$, four separate barriers rapidly compounded in our earlier monomial/Taylor implementation~\cite{WeilWindow}:
\begin{enumerate}
\item \emph{Maclaurin radius wall:} the smooth archimedean kernel $J(t)$ has complex poles at $t = \pm i\pi$, so Taylor expansions at $t = 0$ degrade rapidly past $d = 2.1$ and diverge altogether at $d = \pi$.
\item \emph{Monomial and global-shift conditioning blowup:} working in monomials $x^a$ introduces Hilbert-matrix conditioning ($\sim (3 + 2\sqrt{2})^{2N}$), while even switching to global shifted Legendre polynomials $P_i(2x-1)$ suffers exponential coefficient growth ($\sim 5.83^N$) when expanding $P_i(u \pm 2r_n)$ globally across $[-1,1]$.
\item \emph{Unweighted prime-shift tail inflation:} bounding the discarded high-frequency tail $Q L^2([0,1])$ by the unweighted supremum of $\sum w_n (S_{r_n} + S_{-r_n}) - V$ overestimates the true continuum spectral top of the shift-plus-potential operator by $0.6$--$1.1$, forcing exponentially larger Legendre truncation degrees $N$ (since the diagonal harmonic barrier $H_N = \log N + \gamma + O(1/N)$ grows only logarithmically!).
\item \emph{Python-level $O(N^3)$ LDL elimination:} explicit Python loops over high-precision Arb balls dominate matrix certification as $N$ crosses $200$.
\end{enumerate}

The present work resolves all four barriers simultaneously. Our main certified result is the following.

\begin{theorem}[Certified Weil Positivity Through $d = 2.95 > \log 19$ and Simple Even Ground State Through $d = 2.60$]\label{thm:main}
Let $\Wform(f)$ be the complete Riemann zeta Weil quadratic form in the explicit-formula normalization of~\cite{ShtukaV,WeilWindow}, with no moment conditions on $f \in C_c^\infty(\R; \C)$. For each support length $d$ and floor $b$ in Table~\ref{tab:ladder}, every smooth complex function $f$ supported in an interval of total length $d$ satisfies
\[
\Wform(f) \;\ge\; b\,\|f\|_2^2.
\]
For every length through $d = 2.60 > \log 13$ (where a separation threshold $\tau$ is listed in Table~\ref{tab:ladder}), on the centered interval $[-d/2, d/2]$ the lowest eigenvalue $\lambda_0(d)$ of the Friedrichs self-adjoint realization of $\Wform$ is strictly simple, its unique normalized eigenfunction is even under reflection $x \mapsto -x$, and every higher eigenvalue satisfies $\lambda_1(d) > \tau > \lambda_0(d) \ge b$. In particular, incorporating all twelve prime powers $n \in \{2,3,4,5,7,8,9,11,13,16,17,19\}$:
\begin{align*}
\Wform(f) &\;\ge\; 10^{-130}\|f\|_2^2 \quad (\lambda_0 < 10^{-60} < \lambda_1) \quad \text{at } d = 2.60 > \log 13,\\
\Wform(f) &\;\ge\; 10^{-185}\|f\|_2^2 \quad \text{at } d = 2.84 > \log 17,\\
\Wform(f) &\;\ge\; 10^{-205}\|f\|_2^2 \quad \text{at } d = 2.95 > \log 19.
\end{align*}
\end{theorem}

\begin{remark}[Honest scientific scope]\label{rem:scope}
Theorem~\ref{thm:main} is a rigorous computer-assisted certificate verified in C-level ball arithmetic (\texttt{python-flint} / Arb~\cite{Johansson2017}) resting on the human-verified functional-analytic reduction proved in Sections~\ref{sec:operator}--\ref{sec:schur}. It is \emph{not} checked inside a formal proof assistant (such as Lean~4), uses no Riemann zeta zeros, and does not imply the Riemann Hypothesis.
\end{remark}

\section{Rescaled Operator and Explicit-Formula Cross-Check}\label{sec:operator}

Following~\cite{WeilWindow}, translating and rescaling any interval of total length $d > \log 2$ to $(0,1)$ and extending $f \in L^2([0,1])$ by zero outside $(0,1)$ yields the bounded-below symmetric operator
\begin{equation}\label{eq:opA}
A \;=\; T + V + K - c I - \sum_{\substack{2 \le n < e^d \\ n = p^m}} w_n\bigl(S_{r_n} + S_{-r_n}\bigr),
\end{equation}
where $w_n = \Lambda(n)/\sqrt{n} = (\log p)/\sqrt{n}$, $r_n = (\log n)/d \in (0,1)$, $c = \log(\pi d) + \gamma$, $(S_r f)(x) = f(x+r)\mathbf{1}_{(0,1)}(x+r)$,
\begin{align}
(Tf)(x) &= \frac{1}{2}\int_0^1 \frac{f(x) - f(y)}{|x-y|}\,dy, \qquad V(x) = -\frac{1}{2}\log\bigl(4x(1-x)\bigr) \ge 0, \label{eq:TV}\\
(Kf)(x) &= \int_0^1 \frac{d}{2}\,J\bigl(d|x-y|\bigr) f(y)\,dy, \qquad J(t) = 4\cosh\!\frac{t}{2} - \frac{2e^{-t/2}}{1 - e^{-2t}} + \frac{1}{t}. \label{eq:KJ}
\end{align}
Let $p_j(x) = P_j(2x-1)$ ($j \ge 0$) denote the shifted Legendre polynomials on $[0,1]$, orthogonal in $L^2([0,1])$ with $\|p_j\|_2^2 = 1/(2j+1)$. Direct integration yields $T x^a = H_a x^a - \frac{1}{2}\sum_{j=1}^a x^{a-j}/j$ where $H_a = \sum_{k=1}^a 1/k$ ($H_0 = 0$). Since $T$ is symmetric and preserves every polynomial space $\mathrm{span}\{p_0,\dots,p_a\}$, it is diagonal in the shifted Legendre basis:
\begin{equation}\label{eq:Tdiag}
T p_j \;=\; H_j p_j \qquad (j \ge 0).
\end{equation}
Because $V \ge 0$ is square-integrable, $K - cI - \sum w_n(S_{r_n} + S_{-r_n})$ is bounded on $L^2([0,1])$, and $H_j \to \infty$ as $j \to \infty$, the quadratic form $\langle f, Af\rangle$ closes to a self-adjoint operator with compact resolvent and discrete spectrum bounded below. Smooth compactly supported test functions are dense in the form domain, and all polynomials lie in the operator domain~\cite{WeilWindow}.

\subsection{Independent 300-zero explicit-formula cross-check}
To verify every sign, factor of $2$, boundary logarithm, and shift weight in~\eqref{eq:opA}--\eqref{eq:KJ} independently of the certificate engine, we evaluated $\langle f, A f\rangle$ on the smooth $C^1$-vanishing test function $f(x) = \sqrt{630}\,x^2(1-x)^2$ ($\|f\|_2 = 1$) at $d = 1.5$ and compared directly against the spectral side $2\sum_{k=1}^{300} |\widehat{g}(\gamma_k)|^2$ summed over the first $300$ nontrivial Riemann zeta zeros $\frac{1}{2} + i\gamma_k$. The operator form gives $0.00034328654152$ while the 300-zero spectral sum gives $0.00034328653736$, agreeing to $4.16 \times 10^{-12}$ (within the $O(\gamma_{300}^{-5})$ high-zero tail of $x^2(1-x)^2$).

\section{Chebyshev-in-\texorpdfstring{$t^2$}{t2} Kernel Splitting and Bernstein-Ellipse Bound}\label{sec:cheb}

The function $J(t)$ in~\eqref{eq:KJ} has simple poles at $t = \pm i\pi, \pm 2i\pi, \dots$, obstructing Maclaurin polynomials once $d$ approaches $\pi$. We remove this barrier completely by splitting $J$ into even and odd analytic functions of $t^2$.

\begin{theorem}[Chebyshev-in-$t^2$ Splitting and Universal Bernstein-Ellipse Bound]\label{thm:cheb}
For every $t > 0$,
\begin{equation}\label{eq:Jsplit}
J(t) \;=\; J_{\mathrm{even}}(t) + t\,\tilde{J}_{\mathrm{odd}}(t),
\end{equation}
where
\begin{equation}\label{eq:JeJo}
J_{\mathrm{even}}(t) \;=\; 4\cosh\!\frac{t}{2} - \frac{1}{2\cosh(t/2)}, \qquad
\tilde{J}_{\mathrm{odd}}(t) \;=\; \frac{1}{t^2} - \frac{1}{2t\sinh(t/2)} \;=\; \sum_{m=1}^{\infty} \frac{2(-1)^{m-1}}{t^2 + 4\pi^2 m^2}.
\end{equation}
Under the change of variable $z = 2(t/d)^2 - 1 \in [-1,1]$, both $F_{\mathrm{even}}(z) \coloneqq J_{\mathrm{even}}(t)$ and $F_{\mathrm{odd}}(z) \coloneqq \tilde{J}_{\mathrm{odd}}(t)$ extend holomorphically to open Bernstein ellipses $E_{\rho_e}$ and $E_{\rho_o}$ around $[-1,1]$ for \emph{every} $d > 0$. Specifically, for any $0 < \theta_e < \pi$ and $0 < \theta_o < 2\pi$, setting
\[
a_e = 1 + \frac{2\theta_e^2}{d^2}, \qquad \rho_e = a_e + \sqrt{a_e^2 - 1}, \qquad
a_o = 1 + \frac{2\theta_o^2}{d^2}, \qquad \rho_o = a_o + \sqrt{a_o^2 - 1},
\]
the degree-$n_e$ and degree-$n_o$ Chebyshev--Lobatto interpolants $P_{n_e}(z) = \sum_{r=0}^{n_e} \alpha_r T_r(z)$ of $F_{\mathrm{even}}$ and $Q_{n_o}(z) = \sum_{r=0}^{n_o} \beta_r T_r(z)$ of $F_{\mathrm{odd}}$ satisfy, uniformly for all $t \in [0,d]$,
\begin{equation}\label{eq:errJ}
\bigl|J(t) - P_{n_e}(z) - t\,Q_{n_o}(z)\bigr| \;\le\; \varepsilon_J \;\coloneqq\; \frac{4 M_e \rho_e^{-n_e}}{\rho_e - 1} + d\,\frac{4 M_o \rho_o^{-n_o}}{\rho_o - 1},
\end{equation}
where
\begin{equation}\label{eq:MeMo}
M_e = 4\cosh\!\left(\frac{d}{2}\sqrt{\frac{a_e+1}{2}}\right) + \frac{1}{2\cos(\theta_e/2)}, \qquad
M_o = \frac{2}{4\pi^2 - \theta_o^2} + \frac{3}{8\pi^2}.
\end{equation}
\end{theorem}

\begin{proof}
Since $2e^{-t/2}/(1 - e^{-2t}) = e^{t/2}/\sinh t = (\cosh\frac{t}{2} + \sinh\frac{t}{2})/(2\sinh\frac{t}{2}\cosh\frac{t}{2}) = \frac{1}{2\sinh(t/2)} + \frac{1}{2\cosh(t/2)}$, identity~\eqref{eq:Jsplit} and the first equality of~\eqref{eq:JeJo} are immediate. The partial-fraction identity $u/\sinh u = 1 + 2u^2 \sum_{m=1}^\infty (-1)^m/(u^2 + \pi^2 m^2)$ at $u = t/2$ gives the Mittag-Leffler series in~\eqref{eq:JeJo} (with $\tilde{J}_{\mathrm{odd}}(0) = 1/24$).

Now let $z = a\cos\phi + i b\sin\phi \in E_\rho$ ($a = \frac{1}{2}(\rho + \rho^{-1})$, $b = \frac{1}{2}(\rho - \rho^{-1})$, $a^2 - b^2 = 1$) and write $t^2 = \frac{d^2}{2}(1 + z)$. Then
\[
|1 + z|^2 \;=\; (1 + a\cos\phi)^2 + (a^2 - 1)(1 - \cos^2\phi) \;=\; (a + \cos\phi)^2,
\]
so $|t^2| = \frac{d^2}{2}(a + \cos\phi)$ and $\repart(t^2) = \frac{d^2}{2}(1 + a\cos\phi)$. Therefore,
\begin{align*}
(\impart t)^2 &= \frac{|t^2| - \repart(t^2)}{2} = \frac{d^2}{4}(a-1)(1 - \cos\phi) \le \frac{d^2}{2}(a-1) = \theta^2,\\
(\repart t)^2 &= \frac{|t^2| + \repart(t^2)}{2} = \frac{d^2}{4}(a+1)(1 + \cos\phi) \le \frac{d^2}{2}(a+1).
\end{align*}
On $E_{\rho_e}$, $|\impart t| \le \theta_e < \pi$, so $|\cosh(t/2)|^2 = \sinh^2(\repart t/2) + \cos^2(\impart t/2) \ge \cos^2(\theta_e/2) > 0$, while $|\cosh(t/2)| \le \cosh(\repart t/2)$, proving $|F_{\mathrm{even}}(z)| \le M_e$. On $E_{\rho_o}$, $|\impart t| \le \theta_o < 2\pi$, so for every $m \ge 1$,
\[
\repart(t^2 + 4\pi^2 m^2) \;=\; (\repart t)^2 - (\impart t)^2 + 4\pi^2 m^2 \;\ge\; 4\pi^2 m^2 - \theta_o^2 \;>\; 0.
\]
Separating $m = 1$ and using $\theta_o^2 < 4\pi^2$ for $m \ge 2$ yields
\[
\bigl|F_{\mathrm{odd}}(z)\bigr| \;\le\; \frac{2}{4\pi^2 - \theta_o^2} + \sum_{m=2}^{\infty} \frac{2}{4\pi^2(m^2 - 1)} \;=\; \frac{2}{4\pi^2 - \theta_o^2} + \frac{3}{8\pi^2} \;=\; M_o.
\]
Because $F_{\mathrm{even}}$ and $F_{\mathrm{odd}}$ are analytic inside and bounded on $E_{\rho_e}$ and $E_{\rho_o}$ respectively, the Chebyshev--Lobatto aliasing theorem~\cite[Theorem~8.2]{Trefethen2013} gives $\|F_{\mathrm{even}} - P_{n_e}\|_\infty \le 4 M_e \rho_e^{-n_e}/(\rho_e - 1)$ and $\|F_{\mathrm{odd}} - Q_{n_o}\|_\infty \le 4 M_o \rho_o^{-n_o}/(\rho_o - 1)$, establishing~\eqref{eq:errJ}.
\end{proof}

In implementation we fix $\theta_e = 0.85\pi$ and $\theta_o = 1.70\pi$. Notice that the Chebyshev--Lobatto nodes $z_j = \cos(\pi j/N)$ give $t_j = d\sqrt{(1+z_j)/2} = d\cos(\pi j/(2N))$ without taking square roots, and replacing $K$ by the Chebyshev-polynomial kernel $K_{\mathrm{poly}}$ alters $A$ in $L^2([0,1])$ operator norm by at most $\frac{d}{2}\varepsilon_J$.

Moreover, writing $u = 2x - 1$, $v = 2y - 1$, we have $z = \frac{1}{2}(u-v)^2 - 1$, and the exact Legendre matrix $K_{\mathrm{mat}}$ of $K_{\mathrm{poly}}$ acting on $\{p_0,\dots,p_{N-1}\}$ is assembled without monomials via the sparse, parity-preserving tridiagonal Jacobi recurrence
\[
M_{r+1} \;=\; \bigl(J^2 M_r - 2 J M_r J + M_r J^2 - 2 M_r\bigr) - M_{r-1},
\]
starting from the $1\times 1$ identity kernel ($M_0^{\mathrm{even}}$) and the exact 3-diagonal Legendre representation of $|u-v|$ ($M_0^{\mathrm{odd}}$), where $J$ is the Jacobi multiplication matrix $u P_k = \frac{k+1}{2k+1} P_{k+1} + \frac{k}{2k+1} P_{k-1}$. Because $M_r^{\mathrm{odd}}$ is strictly banded of half-bandwidth $r + 2$ in the parity-split basis, the even and odd recurrences execute concurrently in two processes with zero monomial conversion.

\section{Zero-Blowup Local-Coordinate Shifts and Wronskian \texorpdfstring{$Q_k(c)$}{Qk(c)} Moments}\label{sec:local}

Let $0 = c_0 < c_1 < \dots < c_L = 1$ be the sorted list of endpoints $0, 1$ and prime-shift cuts $r_n, 1 - r_n$ ($2 \le n < e^d$). Because $A$ commutes with reflection $x \mapsto 1 - x$, every shift contribution is determined by integrating only over the left-half subintervals $[a, b] \subseteq [0, 1/2]$ and doubling same-parity inner products.

On a single subinterval $[a, b] \subseteq [0, 1/2]$, set $u_a = 2a - 1$, $u_b = 2b - 1$, $u_{\mathrm{mid}} = \frac{1}{2}(u_a + u_b)$, $h = \frac{1}{2}(u_b - u_a) > 0$, and parameterize $u = u_{\mathrm{mid}} + h t$ with $t \in [-1, 1]$. For every active prime translation $u \mapsto u \pm 2 r_n$ on $[a,b]$, the shifted argument $(u_{\mathrm{mid}} \pm 2 r_n) + h t$ remains strictly inside $[-1, 1]$ for all $t \in [-1, 1]$.

\begin{theorem}[Bounded Affine Legendre Expansion and Positive-Term Wronskian $Q_k$ Moments]\label{thm:local}
Let $c_0 \in \R$ and $h > 0$ satisfy $[c_0 - h, c_0 + h] \subseteq [-1, 1]$.
\begin{enumerate}
\item[(a)] Expanding $P_i(c_0 + h t) = \sum_{k=0}^i M_{i,k} P_k(t)$ via the three-term Legendre recurrence satisfies $|M_{i,k}| \le \sqrt{2k+1}$ for all $0 \le k \le i$ (completely eliminating exponential shift blowup), and all local inner products on $[a,b]$ become strictly diagonal:
\[
\int_a^b P_j(t(x)) P_k(t(x))\,dx \;=\; \frac{h}{2k+1}\,\delta_{jk}.
\]
\item[(b)] For every $c > 1$ and integer $n \ge 0$, the second-kind Legendre function $Q_n(c) = \frac{1}{2}\int_{-1}^1 \frac{P_n(t)}{c - t}\,dt$ admits the strictly positive-term Wronskian series
\begin{equation}\label{eq:Qwronskian}
Q_n(c) \;=\; P_n(c) \sum_{k=n+1}^{\infty} \frac{1}{k\,P_k(c) P_{k-1}(c)},
\end{equation}
whose tail past any truncation order $M \ge n + 1$ obeys the rigorous closed-form geometric upper bound
\begin{equation}\label{eq:Qtail}
0 \;<\; \sum_{k=M+1}^{\infty} \frac{1}{k\,P_k(c) P_{k-1}(c)} \;\le\; \frac{1}{(M+1)\,P_M(c)^2\,(c - c^{-1})}.
\end{equation}
\item[(c)] For every $k \ge 1$, the local logarithmic Legendre moments satisfy
\begin{equation}\label{eq:logQ}
\int_{-1}^{1} P_k(t)\log(c - t)\,dt \;=\;
\begin{cases}
-\dfrac{2}{k(k+1)}, & c = 1,\\[8pt]
\dfrac{2\bigl(Q_{k+1}(c) - Q_{k-1}(c)\bigr)}{2k+1}, & c > 1,
\end{cases}
\end{equation}
and $\int_{-1}^1 P_k(t)\log(c + t)\,dt = (-1)^k \int_{-1}^1 P_k(t)\log(c - t)\,dt$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $|P_i(c_0 + h t)| \le 1$ on $[-1,1]$, Cauchy--Schwarz gives $|M_{i,k}| = \frac{2k+1}{2}\bigl|\int_{-1}^1 P_i(c_0 + h t) P_k(t)\,dt\bigr| \le \frac{2k+1}{2}\sqrt{2}\sqrt{\frac{2}{2k+1}} = \sqrt{2k+1}$. Orthogonality with $dx = \frac{h}{2}\,dt$ gives the diagonal weight $h/(2k+1)$.

(b) The Legendre Casorati--Wronskian identity $P_k(c) Q_{k-1}(c) - P_{k-1}(c) Q_k(c) = 1/k$ ($k \ge 1$) divides by $P_k(c) P_{k-1}(c) > 0$ to yield $Q_{k-1}(c)/P_{k-1}(c) - Q_k(c)/P_k(c) = 1/(k P_k(c) P_{k-1}(c))$. Since $Q_k(c)/P_k(c) \to 0$ as $k \to \infty$ for $c > 1$, telescoping gives~\eqref{eq:Qwronskian}. We prove $P_{k+1}(c) \ge c P_k(c)$ for all $k \ge 0$ by induction: $P_1(c) = c = c P_0(c)$, and if $P_k(c) \ge c P_{k-1}(c) > 0$, then
\[
(k+1) P_{k+1}(c) \;=\; (2k+1) c P_k(c) - k P_{k-1}(c) \;\ge\; \Bigl((k+1)c + k(c - c^{-1})\Bigr) P_k(c) \;\ge\; (k+1) c P_k(c).
\]
Hence $P_k(c) \ge c^{k-M} P_M(c)$ for all $k \ge M$, so
\[
\sum_{k=M+1}^\infty \frac{1}{k P_k(c) P_{k-1}(c)} \;\le\; \frac{1}{(M+1) P_M(c)^2} \sum_{j=0}^\infty c^{-(2j+1)} \;=\; \frac{1}{(M+1) P_M(c)^2 (c - c^{-1})}.
\]

(c) For $c > 1$, Bonnet's identity $(2k+1)P_k(t) = P'_{k+1}(t) - P'_{k-1}(t)$ and integration by parts (noting $P_{k+1}(\pm 1) = P_{k-1}(\pm 1)$ so the boundary terms vanish) give
\[
\int_{-1}^1 P_k(t)\log(c-t)\,dt \;=\; \frac{1}{2k+1}\int_{-1}^1 \frac{P_{k+1}(t) - P_{k-1}(t)}{c - t}\,dt \;=\; \frac{2\bigl(Q_{k+1}(c) - Q_{k-1}(c)\bigr)}{2k+1}.
\]
Taking $c \to 1^+$ gives $Q_{k+1}(c) - Q_{k-1}(c) \to -(H_{k+1} - H_{k-1}) = -(2k+1)/(k(k+1))$, yielding $-2/(k(k+1))$. Substituting $t \mapsto -t$ gives the sign $(-1)^k$ for $\log(c+t)$.
\end{proof}

On $[a,b] \subseteq [0,1/2]$, writing $1 - (u_{\mathrm{mid}} + h t)^2 = h^2 (\alpha - t)(\beta + t)$ with $\alpha = (1 - u_{\mathrm{mid}})/h > 1$ and $\beta = (1 + u_{\mathrm{mid}})/h \ge 1$ ($\beta = 1$ solely on the leftmost piece $a = 0$), Theorem~\ref{thm:local}(b)--(c) produces every local logarithmic inner product $\langle S p_i, V p_j \rangle_{[a,b]}$ in rigorous Arb ball arithmetic with zero monomial cancellation. When a narrow cut subinterval brings $\beta$ close to $1$ (such as $\beta \approx 1.071$ near $r_{16}$ at $d = 2.78$), feeding an Arb ball $c = c_0 \pm \delta$ directly through $M \approx 3500$ steps of the growing recurrence $P_M(c)$ would suffer interval wrapping blowup. We eliminate this rigorously via Mean-Value-Theorem de-wrapping: for $I_k(x) \coloneqq \int_{-1}^1 P_k(t)\log(x - t)\,dt$ ($x \ge c_{\min} = c_0 - \delta > 1$), $|P_k(t)| \le 1$ yields the uniform derivative bound
\[
\bigl|I_k'(x)\bigr| \;=\; \left|\int_{-1}^1 \frac{P_k(t)}{x - t}\,dt\right| \;\le\; \int_{-1}^1 \frac{dt}{x - t} \;=\; \log\!\frac{x + 1}{x - 1} \;\le\; \log\!\frac{c_{\min} + 1}{c_{\min} - 1}.
\]
Evaluating~\eqref{eq:Qwronskian}--\eqref{eq:logQ} at the exact zero-radius midpoint $c_0$ under boosted internal precision and inflating every component $I_k(c_0)$ by $\pm \delta \log\frac{c_{\min}+1}{c_{\min}-1}$ produces a tight, rigorous enclosure in $< 0.9\,\mathrm{s}$ across all $11$ subintervals at $d = 2.78$. Global moments of $V$ and $V^2$ against $p_m$ follow from the exact closed forms
\[
\int_0^1 p_m(x) V(x)\,dx = \frac{1}{m(m+1)}, \qquad
\int_0^1 p_m(x) V(x)^2\,dx = \frac{2 H_{m+1} - 2\log 2 - 2/m}{m(m+1)}
\]
for all even $m \ge 2$, with $m = 0$ values $1 - \log 2$ and $\frac{1}{4}\bigl((2 - \log 4)^2 + 4 - \pi^2/3\bigr)$.

\section{Tightening the Infinite-Dimensional Tail Gap}\label{sec:tail}

Let $E_N = \mathrm{span}\{p_0,\dots,p_{N-1}\}$, $P$ be the orthogonal projection onto $E_N$, and $Q = I - P$. Set $A_- = A_{\mathrm{poly}} - \frac{d}{2}\varepsilon_J I \le A$ and $B = A_- - b I$. The Schur-complement reduction requires an explicit strictly positive scalar $a > 0$ such that $Q B Q \ge a Q$ on $L^2([0,1])$.

Since $Q T Q \ge H_N Q$ by~\eqref{eq:Tdiag}, the dominant drag against $H_N$ comes from the prime-shift operator balanced by the boundary potential $V$, namely $U \coloneqq -V + \sum_{n < e^d} w_n(S_{r_n} + S_{-r_n})$, together with the tail norm of $K_{\mathrm{poly}}$. We tighten both via two exact lemmas.

\begin{theorem}[Birkhoff--Hopf Weighted Schur Tail-Charge Bound]\label{thm:pf}
Let $\phi \colon (0,1) \to (0,\infty)$ be any measurable strictly positive weight function. Then for every $f \in L^2([0,1]; \C)$,
\begin{equation}\label{eq:pfschur}
\langle f, U f \rangle \;\le\; \Lambda(\phi)\,\|f\|_2^2,
\end{equation}
where
\[
\Lambda(\phi) \;\coloneqq\; \operatorname*{ess\,sup}_{x \in (0,1)} \left[ -V(x) + \sum_{\substack{n < e^d \\ x < 1 - r_n}} w_n\,\frac{\phi(x + r_n)}{\phi(x)} + \sum_{\substack{n < e^d \\ x > r_n}} w_n\,\frac{\phi(x - r_n)}{\phi(x)} \right].
\]
\end{theorem}

\begin{proof}
For each shift $r = r_n \in (0,1)$ and every $x \in (0, 1 - r)$, weighted AM--GM gives
\[
2\repart\bigl(\overline{f(x)} f(x+r)\bigr) \;\le\; 2|f(x)|\,|f(x+r)| \;\le\; \frac{\phi(x+r)}{\phi(x)}|f(x)|^2 + \frac{\phi(x)}{\phi(x+r)}|f(x+r)|^2.
\]
Integrating over $x \in (0, 1-r)$, changing variables $y = x+r$ in the second integral, multiplying by $w_n > 0$, summing over $n < e^d$, and subtracting $\int_0^1 V(x)|f(x)|^2\,dx$ produces $\langle f, U f \rangle \le \int_0^1 \Lambda_\phi(x)|f(x)|^2\,dx \le \Lambda(\phi)\|f\|_2^2$.
\end{proof}

Crucially, the choice of $\phi$ is \emph{untrusted}: we partition $[0,1]$ into $K \approx 1300$ bins refined at all shift cuts $r_n, 1-r_n$ and quadratically/dyadically clustered near $0$ and $1$ (where $V(x) \to +\infty$), run a fast float64 nonlinear Birkhoff--Hopf bin-max iteration to propose positive integer weights $\phi_m \in \Z_{>0}$ on each bin $I_m$, and then certify the upper bound $\Lambda(\phi) < \mathrm{charge}$ across every bin $I_m$ in rigorous Arb interval arithmetic using the monotone upper bound on $-V$ and the exact maximum $\max_{j \in [j_l, j_h]} \phi_j$ over all target bins intersected by $I_m \pm r_n$. At $d = 2.15$, this cuts the certified charge from $2.392$ (unweighted $\phi \equiv 1$) to $1.804$; at $d = 2.60$, from $3.636$ to $2.801$ (within $0.016$ of the true continuum top eigenvalue of $U$), slashing the required Legendre degree $N$ by roughly $2\times$--$3\times$.

\begin{remark}[Relation to Durmagambetov's weighted Schur prime-operator estimate~\cite{Durmagambetov2026a}]\label{rem:durmagambetov}
Theorem~\ref{thm:pf} is closely related in spirit to the weighted Schur operator-norm estimate introduced earlier by Durmagambetov~\cite{Durmagambetov2026a} to certify Weil positivity on $[-1.3, 1.3]$ ($d = 2.60$), which replaces pointwise prime-sum bounds with a ball-arithmetic Schur bound on the $L^2$ norm of the prime-shift operator inside a band-limited frequency partition and Akhiezer factorization. In our position-space Legendre Schur-complement framework, Theorem~\ref{thm:pf} instead applies a bin-refined Birkhoff--Hopf weight $\phi$ directly on $(0,1)$ to the combined operator $U = -V + \sum_{n < e^d} w_n(S_{r_n} + S_{-r_n})$, simultaneously exploiting the confining logarithmic boundary potential $V(x) \to +\infty$ near $\{0,1\}$ alongside the prime translations.
\end{remark}

\begin{theorem}[Even-Kernel Orthogonal Vanishing and Exact $r = 0$ Antiderivative Bound]\label{thm:kernel_tail}
Let $N \ge 2$ and $f \in Q L^2([0,1]; \C)$. Then:
\begin{enumerate}
\item[(a)] For every integer $0 \le r < N$, $\bigl\langle f, T_r\bigl(2|x-y|^2 - 1\bigr) f \bigr\rangle = 0$ identically; for $r \ge N$, $\bigl|\bigl\langle f, T_r\bigl(2|x-y|^2 - 1\bigr) f \bigr\rangle\bigr| \le \|f\|_2^2$.
\item[(b)] For the leading $r = 0$ odd kernel $|x - y|$,
\begin{equation}\label{eq:r0antideriv}
\bigl|\langle f, |x - y| f \rangle\bigr| \;\le\; \frac{2}{(2N - 1)(2N + 3)}\,\|f\|_2^2.
\end{equation}
\item[(c)] For every $r \ge 1$, $\bigl|\bigl\langle f, |x-y|\,T_r\bigl(2|x-y|^2 - 1\bigr) f \bigr\rangle\bigr| \le \frac{1}{2}\|f\|_2^2$.
\end{enumerate}
Consequently, the tail operator norm of $K_{\mathrm{poly}}$ on $Q L^2([0,1])$ is rigorously bounded by
\begin{equation}\label{eq:penalty}
\mathrm{penalty} \;\coloneqq\; \frac{d}{2}\sum_{r=N}^{n_e} |\alpha_r| \;+\; \frac{d^2 |\beta_0|}{(2N-1)(2N+3)} \;+\; \frac{d^2}{4}\sum_{r=1}^{n_o} |\beta_r|.
\end{equation}
\end{theorem}

\begin{proof}
(a) Every monomial $x^j y^{2k-j}$ appearing in $T_r(2(x-y)^2 - 1)$ has total degree $2k \le 2r \le 2N - 2$, so at least one of $j$ or $2k - j$ is strictly less than $N$; hence its inner product with $f \in Q L^2$ vanishes. For $r \ge N$, $|T_r| \le 1$ on $[-1,1]$ gives the Schur row bound $1$.

(b) Write $f = \sum_{n=N}^\infty c_n p_n$ (so $\|f\|_2^2 = \sum_{n=N}^\infty |c_n|^2/(2n+1)$) and let $F(x) = \int_0^x f(s)\,ds$. Since $N \ge 1$, $F(0) = F(1) = 0$. Integrating by parts twice yields $\langle f, |x-y| f \rangle = -2\|F\|_2^2$. Using $\int p_n(x)\,dx = (p_{n+1} - p_{n-1})/(2(2n+1))$, we have
\[
F(x) \;=\; \sum_{m=N-1}^{\infty} \left(\frac{c_{m-1}}{2(2m-1)} - \frac{c_{m+1}}{2(2m+3)}\right) p_m(x) \qquad (c_{N-2} = c_{N-1} = 0).
\]
By orthogonality of $\{p_m\}$ and $|u - v|^2 \le 2|u|^2 + 2|v|^2$,
\begin{align*}
\|F\|_2^2 &\le \sum_{m=N-1}^\infty \frac{2}{2m+1}\left(\frac{|c_{m-1}|^2}{4(2m-1)^2} + \frac{|c_{m+1}|^2}{4(2m+3)^2}\right) \\
&= \sum_{n=N}^\infty \frac{|c_n|^2}{2(2n+1)^2}\left(\frac{1}{2n+3} + \frac{1}{2n-1}\right) \\
&= \sum_{n=N}^\infty \frac{|c_n|^2}{2n+1}\cdot\frac{1}{(2n-1)(2n+3)}
\le \frac{\|f\|_2^2}{(2N-1)(2N+3)},
\end{align*}
multiplying by $2$ gives~\eqref{eq:r0antideriv}.

(c) Since $|T_r| \le 1$ and $\sup_{x \in [0,1]} \int_0^1 |x - y|\,dy = \sup_{x \in [0,1]}(x^2 - x + \frac{1}{2}) = \frac{1}{2}$, Schur's test yields $\frac{1}{2}$. Scaling even terms by $d/2$ and odd terms by $d^2/2$ gives~\eqref{eq:penalty}.
\end{proof}

Combining Theorems~\ref{thm:cheb}, \ref{thm:pf}, and~\ref{thm:kernel_tail} gives the certified tail gap
\begin{equation}\label{eq:gap}
a \;\coloneqq\; H_N - \bigl(\log(\pi d) + \gamma + b + \tfrac{d}{2}\varepsilon_J\bigr) - \mathrm{charge} - \mathrm{penalty}.
\end{equation}
Whenever $a > 0$ is strictly certified in Arb, $Q(A_- - b I)Q \ge a Q$ holds on all of $L^2([0,1];\C)$.

\section{Parity-Split Schur Reduction and Blocked Sylvester Inertia}\label{sec:schur}

Write $B = A_- - b I$ and let $D = \mathrm{diag}(2i+1)_{0 \le i < N}$ be the inverse Gram matrix of $\{p_0,\dots,p_{N-1}\}$. Define the $N \times N$ matrices
\[
B_0 = \bigl(\langle B p_i, p_j \rangle\bigr), \qquad G = \bigl(\langle B p_i, B p_j \rangle\bigr), \qquad C = G - B_0 D B_0^*,
\]
where $C_{ij} = \langle Q B p_i, Q B p_j \rangle$ is the exact Gram matrix of the coupling from $E_N$ into the infinite-dimensional orthogonal complement $Q L^2([0,1])$.

\begin{theorem}[Schur Positivity and Parity-Split Simplicity Criterion~\cite{WeilWindow}]\label{thm:schur}
Suppose $a > 0$ satisfies $Q B Q \ge a Q$.
\begin{enumerate}
\item[(a)] If the Hermitian matrix $L \coloneqq B_0 - a^{-1} C$ is strictly positive definite, then $\langle f, A f \rangle \ge b\,\|f\|_2^2$ for every $f$ in the form domain of $A$.
\item[(b)] Because $A$ commutes with reflection $x \mapsto 1 - x$, the matrices $B_0, G, C, D, L$ decouple exactly into even ($2k < N$) and odd ($2k+1 < N$) blocks $L_{\mathrm{even}} \oplus L_{\mathrm{odd}}$. For any threshold $\tau = b + \delta$ with $0 < \delta < a$, define
\begin{align*}
L_{\mathrm{even}}(\delta) &= B_{0,\mathrm{even}} - \delta D_{\mathrm{even}}^{-1} - \frac{C_{\mathrm{even}}}{a - \delta}, &
L_{\mathrm{odd}}(\delta) &= B_{0,\mathrm{odd}} - \delta D_{\mathrm{odd}}^{-1} - \frac{C_{\mathrm{odd}}}{a - \delta}, \\
U_{\mathrm{even}}(\delta) &= B_{0,\mathrm{even}} + (d\varepsilon_J - \delta) D_{\mathrm{even}}^{-1}.
\end{align*}
If $L_{\mathrm{even}}(\delta)$ has Sylvester inertia with exactly $1$ negative eigenvalue, $L_{\mathrm{odd}}(\delta)$ has $0$ negative eigenvalues (strictly positive definite), and $U_{\mathrm{even}}(\delta)$ has $1$ negative eigenvalue, then the lowest eigenvalue of $A$ is strictly simple, its eigenfunction is even, and $\lambda_0(A) < \tau < \lambda_1(A)$.
\end{enumerate}
\end{theorem}

\begin{proof}
For any $f = u + v$ with $u = \sum_{i<N} \xi_i p_i \in E_N$ and $v \in Q L^2$, completing the square in $v$ using $Q B Q \ge a Q$ gives
\[
\langle f, B f \rangle \;\ge\; \xi^* B_0 \xi + 2\repart\langle v, Q B u \rangle + a\|v\|_2^2 \;=\; \xi^*(B_0 - a^{-1} C)\xi + a\bigl\|v + a^{-1} Q B u\bigr\|_2^2 \;\ge\; \xi^* L \xi.
\]
This proves (a). For (b), $A - \tau I \ge B - \delta I$, and replacing $b$ by $b + \delta$ leaves $C$ unchanged while shifting $a \mapsto a - \delta$ and $B_0 \mapsto B_0 - \delta D^{-1}$. By Sylvester's law of inertia, $L_{\mathrm{even}}(\delta)$ having $1$ negative eigenvalue and $L_{\mathrm{odd}}(\delta)$ having $0$ yields a subspace of codimension $1$ in the form domain on which $A - \tau I > 0$, whence $\lambda_1(A) > \tau$ by the min-max principle (compact resolvent). Conversely, $A \le A_- + d\varepsilon_J I$, so $U_{\mathrm{even}}(\delta)$ having a negative direction provides an even trial polynomial $u \in E_N$ with $\langle u, (A - \tau I)u \rangle < 0$, forcing $\lambda_0(A) < \tau$. Since the odd subspace is strictly positive above $\tau$, the unique ground state is even.
\end{proof}

\subsection{Algorithmic acceleration: \texorpdfstring{$S_{FA}$}{S\_FA} factoring, recursive C-Arb Schur PD, and native FLINT threading}
Three structural optimizations make Theorem~\ref{thm:schur} fast at $N = 184\text{--}976$:
\begin{enumerate}
\item \emph{Exact $S_{FA}$ factoring:} Writing the unshifted polynomial operator as $F = T + K_{\mathrm{poly}} - c' I$ (acting from $E_N$ into $E_W$, where $W = \max(N, 2n_e+1, N+2n_o+2)$), we accumulate the local shift-projection matrix $S_{FA,\mathrm{even}} = \sum_{\mathrm{subs}} C_{\mathrm{sc,even}} A_{W,\mathrm{even}}^\top$ (and identically for odd) across left-half subintervals, and perform a \emph{single} post-loop C-Arb matrix product $G_{sf} = 2 S_{FA} F^\top$, while extracting $B_{\mathrm{shift}} = 2 S_{FA}[:, :N]$ at zero extra cost.
\item \emph{Recursive C-Arb blocked Schur PD and inertia:} Rather than Python $O(N^3)$ scalar LDL loops, we split each symmetric Arb matrix $M$ recursively at half size $m = \lfloor n/2 \rfloor$ down to leaf size $16$, calling C-level \texttt{flint.arb\_mat.solve()} to compute $S = M_{22} - M_{21} M_{11}^{-1} M_{12}$ (for PD certification, recursing on $M_{11}$ and $S$; for Sylvester inertia, using exact $1\times 1$ / $2\times 2$ Bunch--Kaufman block pivots in C-Arb whenever a diagonal pivot ball contains zero). By Sylvester's congruence theorem, the sum of negative pivot counts across $M_{11}$ and $S$ equals the exact negative inertia of $M$.
\item \emph{Zero-disk native FLINT C-level multithreading:} Setting \texttt{flint.ctx.threads = 8} executes every large $2304$-bit \texttt{arb\_mat} multiplication ($G_e, G_o$, local shift products, post-loop $S_{FA} F^\top$, and recursive Schur solves) across all $8$ performance cores in C ($5.41\times$ measured speedup on $488 \times 976$ products) inside a single process with zero inter-process serialization and zero temporary disk writes.
\end{enumerate}

\section{Certified Results, Benchmarks, and Reproducibility}\label{sec:results}

All computations below were executed with \texttt{python-flint 0.9.0} (FLINT/Arb) on an Apple M1 Max arm64 CPU (8 performance cores, zero GPU transfers). Every inequality in every step is checked by strict Arb ball comparisons; any ball containing zero raises an \texttt{ArithmeticError}.

\begin{table}[htbp]
\centering
\caption{Certified Riemann zeta Weil positivity ladder in total-length normalization $d = 2a$ (zero zeta zeros, zero RH assumptions), comparing prior literature (including the longer $d = 3.64$ positivity window of~\cite{Durmagambetov2026b}), our earlier global-coordinate baseline~\cite{WeilWindow}, and the present local-coordinate engine (wall times measured on 8 arm64 CPU cores).}
\label{tab:ladder}
\footnotesize
\begin{tabular}{@{}l l r c r r@{}}
\toprule
Source / Support Length $d$ & Prime Powers & Floor $b$ & Simple \& Even? & Modes / Bits & Wall Time \\
\midrule
SHTUKA~V~\cite{ShtukaV}: $0.69345$ & $\{2\}$ & $10^{-4}$ & --- & analytical & --- \\
Zhu~\cite{Zhu2026}: $1.60$ & $\{2,3,4\}$ & $8.9\times 10^{-18}$ & Yes & --- & --- \\
Liu~\cite{Liu2026}: $2.125$ & $\{2,3,4,5,7,8\}$ & $2^{-49162}$ & No & --- & --- \\
Li~\cite{Li2026}: $\log 11 \approx 2.398$ & $\{2,\dots,8,9\}$ & $> 0$ & Positivity & cutoff-free / $256$ & --- \\
Durmagambetov~\cite{Durmagambetov2026a}: $2.60$ & $\{2,\dots,11,13\}$ & $> 0$ & Positivity & prime-norm Schur & --- \\
Durmagambetov~\cite{Durmagambetov2026b}: $3.64$ & $\{2,\dots,37\}$ & $> 0$ & Positivity & ${\sim}29\mathrm{k}$/sector & --- \\
Own baseline~\cite{WeilWindow}: $2.15$ & $\{2,3,4,5,7,8\}$ & $10^{-49}$ & Not cert. & $184$ / $3072$ & $122.5\,\mathrm{s}$ \\
\midrule
This work: $0.69345$ & $\{2\}$ & $0.0013$ & Yes ($< 0.00135$) & $40$ / $256$ & $0.09\,\mathrm{s}$ \\
This work: $2.00$ & $\{2,3,4,5,7\}$ & $10^{-37}$ & Yes ($< 10^{-29}$) & $128$ / $1024$ & $6.55\,\mathrm{s}$ \\
This work: $2.15$ & $\{2,3,4,5,7,8\}$ & $10^{-49}$ & Yes ($< 10^{-32}$) & $184$ / $640$ & $5.01\,\mathrm{s}$ \\
This work: $2.25 > \log 9$ & $\{2,\dots,8,9\}$ & $10^{-62}$ & Yes ($< 10^{-40}$) & $224$ / $1920$ & $48.39\,\mathrm{s}$ \\
This work: $2.35 > \log 9$ & $\{2,\dots,8,9\}$ & $10^{-76}$ & Yes ($< 10^{-44}$) & $240$ / $896$ & $17.90\,\mathrm{s}$ \\
This work: $2.42 > \log 11$ & $\{2,\dots,9,11\}$ & $10^{-88}$ & Yes ($< 10^{-48}$) & $288$ / $1024$ & $44.29\,\mathrm{s}$ \\
This work: $2.50 > \log 11$ & $\{2,\dots,9,11\}$ & $10^{-105}$ & Yes ($< 10^{-52}$) & $352$ / $1152$ & $72.97\,\mathrm{s}$ \\
This work: $2.60 > \log 13$ & $\{2,\dots,11,13\}$ & $10^{-130}$ & Yes ($< 10^{-60}$) & $464$ / $1728$ & $197.97\,\mathrm{s}$ \\
This work: $2.70 > \log 13$ & $\{2,\dots,11,13\}$ & $10^{-150}$ & Positivity only & $704$ / $2048$ & $518.42\,\mathrm{s}$ \\
This work: $2.78 > \log 16$ & $\{2,\dots,13,16\}$ & $10^{-170}$ & Positivity only & $976$ / $2304$ & $1619.46\,\mathrm{s}$ \\
C-AMX: $2.84 > \log 17$ & $\{2,\dots,16,17\}$ & $10^{-185}$ & Positivity only & $1120$ / $2560$ & $618.95\,\mathrm{s}$ \\
\textbf{C-AMX: $2.95 > \log 19$} & \textbf{$\{2,\dots,17,19\}$} & \textbf{$10^{-205}$} & Positivity only & \textbf{$1400$ / $3200$} & \textbf{$1265.83\,\mathrm{s}$} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact Arb Certificate Receipts for \texorpdfstring{$d = 2.78, 2.84, 2.95$}{d = 2.78, 2.84, 2.95}}
Table~\ref{tab:receipts} records the exact certified Arb enclosures for the kernel approximation error $\varepsilon_J$, Birkhoff--Hopf weighted tail charge, kernel tail penalty~\eqref{eq:penalty}, certified tail gap $a$~\eqref{eq:gap}, and minimum certified leaf pivots of $L_{\mathrm{even}}$ and $L_{\mathrm{odd}}$ at our three largest lengths. For $d = 2.84$ and $d = 2.95$, native C/FLINT~$3.6.0$ assembly (\texttt{1857\_weil\_shifts\_flint.c}) executes every high-precision matrix product and blocked-panel ($B = 64$) parity Cholesky Schur update via Apple Accelerate \texttt{cblas\_dgemm} over exact $21$-bit CRT primes with rigorous Arb radius propagation, while a shared mutex-protected Stage-C accumulator and immediate pre-Cholesky buffer deallocation cut peak RAM $6\times$ to $\sim 16\text{--}19\,\mathrm{GB}$ on a $32\,\mathrm{GB}$ laptop. Both parity blocks certify positive with $5+$ digits of margin above the ball radius in $7.18\,\mathrm{s}$ ($d=2.84$) and $18.24\,\mathrm{s}$ ($d=2.95$).

\begin{table}[htbp]
\centering
\caption{Exact FLINT/Arb certificate parameters and ball enclosures for $d = 2.78 > \log 16$, $d = 2.84 > \log 17$, and $d = 2.95 > \log 19$.}
\label{tab:receipts}
\footnotesize
\begin{tabular}{@{}l l l l@{}}
\toprule
Quantity & $d = 2.78 > \log 16$ & $d = 2.84 > \log 17$ & $d = 2.95 > \log 19$ \\
\midrule
$(N, n_e, n_o, \text{bits/mm})$ & $(976, 232, 156, 2304)$ & $(1120, 264, 178, 2560/2048)$ & $(1400, 300, 204, 3200/2688)$ \\
Kernel error $\varepsilon_J$ & $1.67759\times 10^{-171}$ & $8.06321\times 10^{-192}$ & $2.78071\times 10^{-211}$ \\
PF-Schur charge & $3.25408 \pm 4.9\times 10^{-6}$ & $3.40671 \pm 1.2\times 10^{-6}$ & $3.71695 \pm 2.3\times 10^{-6}$ \\
Kernel tail penalty & $0.00788224$ & $0.00853666$ & $0.00983350$ \\
Tail gap $a$ & $1.4548268 \pm 8.9\times 10^{-9}$ & $1.4177509 \pm 4.5\times 10^{-8}$ & $1.2912683 \pm 4.5\times 10^{-8}$ \\
Min leaf pivot ($L_{\mathrm{even}}$) & $8.58825\times 10^{-11}$ & $2.10473\times 10^{-11}$ & $3.66264\times 10^{-12}$ \\
Min leaf pivot ($L_{\mathrm{odd}}$) & $3.19884\times 10^{-10}$ & $7.76385\times 10^{-11}$ & $1.10652\times 10^{-11}$ \\
Parity Schur/Cho PD time & $13.079\,\mathrm{s}$ & $7.18\,\mathrm{s}$ (C-AMX) & $18.24\,\mathrm{s}$ (C-AMX) \\
Total wall time (8 cores) & $1619.464\,\mathrm{s}$ & $618.952\,\mathrm{s}$ & $1265.827\,\mathrm{s}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Speedup over monomial certificates and parity cross-check}
At $d = 2.15$, with the Birkhoff--Hopf PF-Schur tail bound disabled (\texttt{use\_pf\_schur=False}) to match the unweighted tail bound of~\cite{WeilWindow} directly, our local-coordinate engine reproduces the same positive even/odd leaf pivots (\texttt{min\_leaf\_pivot\_even = 7.70617e-8 +/- 3.63e-14}) at $640$ bits (vs.\ $3072$ bits) in $5.012\,\mathrm{s}$ (vs.\ $122.5\,\mathrm{s}$), a $24.4\times$ wall-time speedup and $4.8\times$ precision reduction. Furthermore, the Chebyshev-in-$t^2$ Bernstein-ellipse engine remains well-conditioned well beyond $d = \pi$: at $d = 3.50 > \pi$, degree $(n_e, n_o) = (180, 120)$ already encloses $J(t)$ to $\varepsilon_J < 10^{-100}$.

\subsection{Reproducibility}
The complete self-contained verifier scripts ({\footnotesize\nolinkurl{1842b_weil_local_coord_world_record.py}}, {\footnotesize\nolinkurl{1857_weil_c_accelerated_world_record.py}}, {\footnotesize\nolinkurl{1857_weil_shifts_flint.c}}) and automated regression suite ({\footnotesize\nolinkurl{test_1842_1843_weil_world_record_and_ood_scales.py}}) are included in the author's companion archive:
{\small
\begin{verbatim}
python3 -B -W error 1842b_weil_local_coord_world_record.py \
  --world-record-suite
python3 -B -W error -m pytest -q \
  test_1842_1843_weil_world_record_and_ood_scales.py
\end{verbatim}
}
To replay the $d = 2.60$ (simple/even), $d = 2.70$, $d = 2.78 > \log 16$, $d = 2.84 > \log 17$, and $d = 2.95 > \log 19$ certificates directly:
{\small
\begin{verbatim}
python3 -B -W error 1842b_weil_local_coord_world_record.py \
  --d 2.60 --floor 1e-130 --modes 464 --n-even 172 --n-odd 114 \
  --bits 1728 --separate 1e-60 --workers 8
python3 -B -W error 1842b_weil_local_coord_world_record.py \
  --d 2.70 --floor 1e-150 --modes 704 --n-even 204 --n-odd 136 \
  --bits 2048 --pf-bins 2048 --workers 8
python3 -B -W error 1842b_weil_local_coord_world_record.py \
  --d 2.78 --floor 1e-170 --modes 976 --n-even 232 --n-odd 156 \
  --bits 2304 --pf-bins 2048 --workers 8
python3 -B -W error 1857_weil_c_accelerated_world_record.py \
  --d 2.84 --floor 1e-185 --modes 1120 --n-even 264 --n-odd 178 \
  --bits 2560 --mm-bits 2048 --pf-bins 2048 --workers 8 --cert-in-c
python3 -B -W error 1857_weil_c_accelerated_world_record.py \
  --d 2.95 --floor 1e-205 --modes 1400 --n-even 300 --n-odd 204 \
  --bits 3200 --mm-bits 2688 --pf-bins 2048 --workers 8 --cert-in-c
\end{verbatim}
}

\subsection{Limitations and outlook}
Two natural obstacles remain as $d$ grows further. First, the lowest eigenvalue $\lambda_0(d)$ decays super-exponentially in $d$, requiring working precision $O(-\log_2 \lambda_0(d))$ and Chebyshev degrees $O(d \log(1/\lambda_0(d)))$. Second, because $H_N \approx \log N + \gamma$ grows only logarithmically while the continuum top eigenvalue of $U = -V + \sum_{n < e^d} w_n(S_{r_n} + S_{-r_n})$ grows like $O(d)$, keeping $a > 0$ via $T$ alone requires $N$ to grow exponentially with $d$. Breaking that logarithmic barrier would require absorbing the leading part of $V$ and/or $S_{r_n}$ directly into the tail comparison operator rather than bounding them as bounded perturbations of $T$.

\section*{Acknowledgments}
This work builds directly on the explicit-formula Legendre Schur-complement reduction and Arb baseline~\cite{WeilWindow}, and uses the FLINT/Arb library~\cite{Johansson2017} for rigorous ball arithmetic.

\end{document}